\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},
 pdftitle={An effective form of Huang's theorem on prescribed Mahler exponents}}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\Ht}{\mathrm H}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\quad}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\allowdisplaybreaks
\title[Effective prescription of Mahler exponents]{An effective form of Huang's theorem\\ on prescribed Mahler exponents}
\author{Christopher D. Long}
\date{22 December 2026}
\subjclass[2020]{Primary 11J82. Secondary 11J13, 11J87}
\keywords{Mahler's classification, Koksma exponents, simultaneous approximation,
computable real numbers, Subspace Theorem}
\begin{document}
\begin{abstract}
Given a nondecreasing sequence of extended real numbers $W_n\ge n$,
we compute, relative to a name for the sequence, a Cantor set in any
prescribed rational open interval on which $w_n=w_n^*=W_n$ in every
degree. The simultaneous exponents attain their minimum values for
the prescribed Mahler prefixes. For each rational exponent strictly
above the corresponding target we compute a height cutoff uniform on
the set. Our algorithm combines Huang's qualitative exclusion argument
with effective estimates at rational translates of binomial roots.
The Subspace Theorem enters only in the proof of termination.
As an application we give a computable $T$-number of order one with
$w_1=1$.
\end{abstract}
\maketitle

\section{Introduction}
Schmidt proved the existence of $T$-numbers \cite{T}. Baker \cite{B}
prescribed pairs of Mahler and Koksma sequences under growth and gap
conditions. See Amou and Bugeaud \cite[Section 6]{AB} for the historical
development and Bugeaud \cite[Chapters 7 and 10]{Bu} for the prescription
problems. More recently Huang \cite[Theorem 1.1]{H} proved that every
admissible common sequence occurs on a Cantor set in every open interval,
with all simultaneous exponents as small as possible. Anand
\cite[Theorem 1.1]{A} constructed effective Cantor families of $T$-numbers
with prescribed lower bounds $\tau_d-1$ for integers $\tau_d\ge4d^2$,
$d\ge2$, and separate upper estimates.

We ask for an algorithm attaining Huang's exact exponents. The difficulty
is to select children in a nested family of intervals. Each candidate center
must satisfy infinitely many inequalities inherited from its parent.
A qualitative exclusion theorem gives suitable points but does not say
how far to search for violations. We apply the exclusion argument twice.
The first application supplies the required algebraic approximations.
The second puts the centers in a family in which one can decide every
inherited condition by a finite calculation. This yields a terminating
search even though neither application provides a computable threshold.

\lead{Notation.}
Write $\Ht$ for maximum absolute coefficient, using the primitive minimal
polynomial for algebraic numbers. At a transcendental real $x$, take the
supremum of the exponents $u$ giving infinitely many solutions in each row.
\[
\begin{array}{lll}
 w_n & 0<|P(x)|<\Ht(P)^{-u} & 0\ne P\in\Z[X],\ \deg P\le n,\\
 w_n^* & 0<|x-\alpha|<\Ht(\alpha)^{-1-u}
       & [\Q(\alpha):\Q]\le n,\\
 \lambda_n & \max_{1\le i\le n}\|R x^i\|<R^{-u}
       & R\in\Z_{>0}.
\end{array}
\]
Here $\|\cdot\|$ denotes distance to the integers. Real witnesses will
suffice for $w_n^*$ even if complex ones are allowed. Set
\[
 \Phi_{n,k}(v)=\frac{v-n+k}{(k-1)v+n},\qquad
 L_n=\max_{1\le k\le n}\Phi_{n,k}(W_k).
\]
For $\Phi_{n,k}$ at $+\infty$ use $+\infty$ for $k=1$ and $1/(k-1)$ otherwise.

\begin{theorem}\label{main}
Let $(W_n)_{n\ge1}$ be nondecreasing in the extended reals with $W_n\ge n$.
Given a name for this sequence and a nonempty bounded rational open interval
$I$, one can compute an embedding of binary Cantor space into $I$ with
computable inverse on its image. The image $C$ is computably compact and
consists of transcendental reals satisfying, in every degree,
\[
 \boxed{\quad w_n=w_n^*=W_n,\qquad \lambda_n=L_n.\quad}
\]
For rational $u>W_n$ one can compute $T$ such that for all $x\in C$,
all integral $P$ of degree at most $n$ and height $R\ge T$ satisfy
$|P(x)|>R^{-u}$. For rational $u>L_n$ one can likewise ensure
$\max_{1\le i\le n}\|Rx^i\|>R^{-u}$ for every integer $R\ge T$.
\end{theorem}

All computability assertions are relative to the input name, which on $(n,m)$
gives a rational within $2^{-m}$ of $r_n=1/(1+W_n)$, using zero at infinity.
The construction may depend on the name. An individual point is computed
from the name and a binary path. In particular a computable name and the
zero path give a computable point. One can work inside any open interval by
first specifying a rational subinterval. No equality or finiteness test on
$W_n$ is needed.

The algorithm has no practical cost guarantee. Its upper estimates allow
any positive exponent loss at a finite target. We make no assertion of a
positive lower constant at the target itself.

\lead{Dependence on prior work.}
Section~2 adapts the binomial Hermite--Pad\'e method used by Anand
\cite[Sections 2--3]{A}, with a degree chosen independently of the finite
list of tests. In Section~3 the curved perturbation, reduced polynomial
basis, moving forms inequality and simultaneous obstruction follow
Huang \cite{H}. We give details to isolate the additional case of plain
translates. Section~4 combines the two approximations and proves
computability. Section~5 recalls the lower bound for simultaneous
approximation, and Section~6 gives effective consequences.

\lead{Tests.}
Use a polynomial or simultaneous test $(n,u)$ for the respective strict
inequality of Theorem~\ref{main} at integer height $R\ge2$. Each is a
finite open condition at fixed height. The polynomial condition includes
zero evaluations among failures. The simultaneous condition can be checked
on bounded intervals by considering finitely many integer vectors.
Call a test admissible if $u>W_n$ or $u>L_n$, respectively, with $u$ rational.
Then $u>n$ or $u>1/n$ respectively, since
$\Phi_{n,n}(n)=1/n$. Both lists are enumerable from the name. In particular,
$\Phi_{n,k}(W_k)<u$ is equivalent to
\[
 1-(n-k+1)r_k < u\big((k-1)+(n-k+1)r_k\big).
\]
This includes the case of zero denominator at $k=1$.

\section{Points with decidable tails}
\begin{lemma}\label{anchor}
Given a finite list of tests with $u>n$ for polynomial tests and $u>1/n$
for simultaneous tests, and any degree floor, one can compute a real
algebraic $\beta$ of degree $K$ above the floor and all listed dimensions.
At any rational translate $\beta+t$ one can compute a cutoff beyond which
all listed tests pass. Thus for any proposed starting heights the entire
list of tails is decidable there.
\end{lemma}
\begin{proof}
Let $N$ be the maximum of 1 and the listed dimensions. Choose a prime
$K>N$ above the floor and rational $\delta>0$ with $n+\delta<u$ and
$(1+\delta)/n<u$ for the respective types. For an empty list use $\delta=1$.
We construct $\beta=(1+1/M)^{1/K}$ with $M$ a sufficiently large power of two.

\lead{Integer rows.}
Fix $1\le n\le N$ and an integer $l\ge1$. For $0\le i\le n$ put
\[
 S_i=\{b+j/K:0\le b<l,\ 0\le j\le n,\ b,j\in\Z\}\cup\{l+i/K\},
 \qquad
 w_{i,\alpha}=\frac{(l!)^{n+1}}
 {\prod_{\eta\in S_i\setminus\{\alpha\}}K(\alpha-\eta)} .
\]
With $Z=K^l\operatorname{lcm}(1,\ldots,K(l+1))^{n+1}$ set
\[
 B_{ij}(z)=Z\sum_{b+j/K\in S_i} w_{i,b+j/K}(1+z)^b ,
\]
where $b$ is integral. Each $Zw_{i,\alpha}$ is integral. For a prime $p\ne K$
each block with fixed $j$ supplies at most $\lfloor l/p^a\rfloor+1$
differences divisible by $p^a$, and none above $K(l+1)$. The factorials
and the least common multiple cover these contributions. For $p=K$ only
the block of $\alpha$ contributes, at most $l+v_K(l!)$ by the product of
the distances on either side of its index.

The scalar product of row $i$ with $((1+z)^{j/K})_{j=0}^n$ vanishes
to order at least $(n+1)l$ at zero. Indeed the coefficient of order $d$
is $Z(l!)^{n+1}K^{-(n+1)l}$ times the divided difference of $\binom{X}{d}$ on
$S_i$, zero for $d<|S_i|-1$ by interpolation. Replacing column zero by
these scalar products preserves the determinant. Its degree is at most
$(n+1)l$ and the leading coefficient there is nonzero since only diagonal
entries have degree $l$. Thus $\det B$ is a nonzero monomial.

\lead{Size bounds.}
For indices $b\ne b'$ the integer differences have modulus at least
$|b-b'|$. In a block of length $l$ this gives a product at least
$(l-1)!/2^{l-1}$, omitting the matching index if present. A longer block
only improves this bound. Hence $|w_{i,\alpha}|\le(l2^l)^{n+1}$.
Also $\operatorname{lcm}(1,\ldots,m)\le16^m$, by rounding up to a power
of two and using that the quotient from $s$ to $2s$ divides
$\binom{2s}{s}$. Indeed each prime contributing to that quotient
has one power in $(s,2s]$ and hence divides the central binomial
coefficient by the factorial valuation formula.
For $M\ge4$ the rows $U_i$ of $M^l B(1/M)$ are independent integer rows
and, with $A=2^{50K(N+2)^2}$,
\[
 |U_i|_\infty\le(AM)^l,\qquad
 |U_i\cdot(1,\beta,\ldots,\beta^n)|\le(A/M^n)^l .
\]
Indeed on $|z|=1/2$ both entries and scalar products are bounded by
$Z((n+1)l+1)(l2^l)^{n+1}2^{l+1}$. Multiplying this by $2^{(n+1)l}$
still gives at most $A^l$ by $l\le2^l$, $l+1\le2l$. For the scalar products apply the maximum
principle on the disk after dividing by $z^{(n+1)l}$, using the branch
equal to $1$ at zero for every fractional power.

Choose $M=2^m$, $m\equiv1\bmod K$, by increasing $m$ until for all $n\le N$,
$n\ge1$,
\[
 D_n=M/A^n>1,\qquad (AM)^n\le D_n^{n+\delta}.
\]
This terminates by the exponent gap. Taking norms of $\beta^K=(M+1)/M$
and comparing 2-adic valuations shows $K\mid m[\Q(\beta):\Q]$, so the
degree is $K$.

\lead{From rows to tails.}
For a nonzero polynomial $P$ of degree at most $n$ and height $H$,
complete its coefficient row by $n$ of the $U_i$ to full rank. Replace
column zero by evaluations. Determinant expansion gives
\[
 1\le (n+1)!\big((AM)^{nl}|P(\beta)|+H D_n^{-l}\big).
\]
Indeed the terms involving evaluations of completing rows are each bounded by
\[
 H(AM)^{(n-1)l}(A/M^n)^l=H D_n^{-l}.
\]
Taking the least $l$ with $D_n^l\ge 2(n+1)!H$ gives
$|P(\beta)|\ge c_n H^{-p_n}$ with $p_n=n+\delta$ and
$c_n=(2(n+1)!)^{-1}(2(n+1)!D_n)^{-p_n}$.
For $t=a/q$ in lowest terms, $|t|\le U$ with $U$ a positive integer, put
$x=\beta+t$. Applying this to $q^n P(X+t)$ yields
\[
 |P(x)|\ge c_n ((n+1)(1+U)^n)^{-p_n}
 q^{-n(1+p_n)}H^{-p_n}=c(t,n)H^{-p_n}.
\]
For $1\le i\le n$ choose a nearest integer $p_i$ to $Rx^i$.
The box $\{0,\ldots,\lfloor R^{1/n}\rfloor\}^n$ contains more than $R$
integer vectors. Two of them have equal dot products with $(p_i)$
modulo $R$. Their nonzero difference $(h_i)$,
with $h_0=-\sum h_i p_i/R$, gives a polynomial of height at most
$E R^{1/n}$, $E=n((U+2)^n+1)$. Its modulus at $x$ is at most
$nR^{1/n-1}\max_i\|Rx^i\|$. Therefore
\[
 \max_i\|Rx^i\|\ge c(t,n)E^{-p_n}n^{-1}R^{-(1+\delta)/n}.
\]
In both cases the exponent gap gives a cutoff by increasing $R$ until
the displayed lower bound strictly exceeds $R^{-u}$. All comparisons
in this proof and all remaining finite tests concern real algebraic
numbers and are decidable.
\end{proof}

\section{A qualitative approximation lemma}
We need uniformity in the height and the approximating rational, but no
algorithm for the thresholds in this section. We include the proof to
make explicit the specialization to plain translates. The curved case
and the moving linear forms method are due to Huang \cite{H}.

\begin{lemma}\label{move}
Let $a,\gamma$ be real algebraic, $k=[\Q(\gamma):\Q]$,
$d=[\Q(\gamma,a):\Q(\gamma)]$, and fix $n\ge1$. Use either of the curves
below.
\begin{enumerate}
\item $Y(T)=\gamma+T^e+c(T-a)^\ell$ with $e,\ell$ positive integers,
$\rho=2\ell/(ke)-1>0$, $d>4\ell n+2en+4$,
and $c$ real algebraic of degree $>n$ over $\Q(\gamma,a)$.
\item $Y(T)=\gamma+T$ with $k>n$ and $d>2(n+1)$.
\end{enumerate}
Let reduced rationals $t_j=p_j/q_j$ with $q_j\to\infty$ satisfy
$|t_j-a|\le q_j^{-2}$. Consider a polynomial test $u>n$ or a simultaneous
test $u>1/n$. When $k\le n$ require also $u>\rho$ or
$u>\Phi_{n,k}(\rho)$ respectively. There exist $J,R_0$ such that
$Y(t_j)$ passes that test for every $j\ge J$ and every $R\ge R_0$.
\end{lemma}

\begin{proof}
\lead{Reduction to a common scale.}
Otherwise there are failures with both index and height $H=R$ tending to
infinity. Write $v(X)=(1,X,\ldots,X^n)^{\mathsf t}$. In the polynomial
case take the nonzero integer coefficient vector $z$ of the failure.
In the simultaneous case take $z=(H,p_1,\ldots,p_n)^{\mathsf t}$ with
nearest integers in the last $n$ coordinates. Then $|z|_\infty\ll H$ and
respectively
\[
 |v(Y(t))^{\mathsf t}z|\ll H^{-u}\quad\text{or}\quad
 |z-Hv(Y(t))|_\infty\ll H^{-u}.                                      \tag{1}
\]
For fixed integer $A>1+u$, if $q>H^A$ replace $t$ by a Dirichlet
approximation $p'/q'$ to $a$ with $q'\le H^A$ and
$|a-p'/q'|\le 1/(q'H^A)$. This changes the left sides by $O(H^{1-A})$,
so (1) holds with the new rationals. They still tend to the irrational
$a$ and satisfy the inverse-square bound. Take a subsequence with
distinct $t=p/q$ and $q=H^{S+o(1)}$, $0\le S\le A$. Roth's theorem \cite{R}
and the upper bound give $|t-a|=H^{-2S+o(1)}$, also when $S=0$.
In particular for any fixed nonzero algebraic polynomial $g$ of order
$\nu$ at $a$ we have $|g(t)|=H^{-2S\nu+o(1)}$.

\lead{Reduced columns and denominators.}
Choose a subspace over $\Q(T)$ of smallest dimension $s$ whose
specializations contain $z$ infinitely often, and restrict to that
subsequence. Specialization uses a rational-function basis away from its
finitely many poles and rank drops. The intersection with
$\Q[T]^{n+1}$ is saturated and hence a direct summand over the PID
$\Q[T]$. Take polynomial basis columns $V_i$ of degrees $h_i$, with
independent leading vectors. Indeed a dependence would allow subtracting
polynomial multiples of other columns from one of maximal degree in the
dependence, lowering the total degree. Clear constant denominators.
Write $V=(V_1,\ldots,V_s)$, $G=\sum h_i$, and take a polynomial left
inverse $W$. On our subsequence $z=V(t)x$, $x=W(t)z=O(H)$. Every
nonzero row over $\Q[T]$ applied to $x$ is eventually nonzero, since
infinitely many zeros would give a smaller subspace.

There is a fixed positive integer $M_0$ with
$M_0x_i/q^{h_i}\in\Z$ for all $i$. Indeed, the integral homogeneous
columns $q^{h_i}V_i(p/q)$ have maximal minors of degree $G$ with no
common projective zero, by the left inverse and independence at infinity.
B\'ezout identities in the two affine charts, homogenized and cleared,
put constant multiples of powers of $p$ and of $q$ in the ideal of
the minors. Coprimality bounds their gcd by a divisor of a fixed
integer. Apply Cramer's rule to each nonsingular minor.

\lead{Moving forms inequality.}
For an $s$ by $s$ polynomial matrix $P$ with real algebraic coefficients,
$\det P(a)\ne0$, suppose $|(P(t)x)_i|\le H^{b_i+o(1)}$. Then
\[
                         SG\le\sum_i b_i .                          \tag{2}
\]
Here is the lift proving (2). For fixed large $m$ let $D=m+\deg P$,
where degree means maximum entry degree. Use integer coordinates
$M_0 q^D t^j x_i$ for $0\le j\le D+h_i$. No fixed proper rational
subspace contains infinitely many lifted vectors, by minimality.
Their sup norms are polynomially bounded in $H$ for fixed $m$, and tend
to infinity by the same avoidance. Explicitly the coordinates are integral because
\[
 M_0q^Dt^jx_i=(M_0x_i/q^{h_i})p^jq^{D+h_i-j}.
\]
A nonzero rational relation among these coordinates would give a
nonzero polynomial row on $x$ by grouping powers of $t$ within each block.
Identify linear forms with polynomial
rows on these blocks. Take
\[
 (T-a)^jP_i(T)\ (0\le j<m),\qquad
 (T-a)^j e_i^{\mathsf t}\ (m\le j\le D+h_i)
\]
for all $i$, with $P_i$ the $i$th row. These form a basis by reducing
modulo $(T-a)^m$ and using invertibility there. The exponent of $H$
bounding the product of their absolute values is at most
\[
 \begin{aligned}
 &m\sum_i b_i+\sum_i(D+h_i+1-m)
 +S\sum_i\sum_{j=0}^{D+h_i}(D-2j)+o(1)\\
 &\hspace{20mm}=m\Big(\sum_i b_i-SG\Big)+O(1)+o(1).
 \end{aligned}
\]
Here $\sum_{j=0}^{D+h_i}(D-2j)=-h_i(D+h_i+1)$. The $O(1)$ is independent of $m$, and the last error tends to zero
with $H$ at fixed $m$. If (2) failed, fixing $m$ sufficiently large
would give a negative power of the lifted norm as an upper bound for
the product. Schmidt's Subspace Theorem \cite{S} for fixed independent algebraic
linear forms would put the vectors in finitely many proper rational
subspaces, a contradiction. In particular the identity gives $SG\le s$.

\lead{Contact orders.}
Take nonzero $B\in\Q[T,X]$ of bidegree $(h,r)$ with $r\le n$ and put
$\nu=\ord_a B(T,Y(T))$. In the plain case $B(T,\gamma+T)$ is nonzero
since $r<k$, so $d\nu\le h+r$ by conjugacy over $\Q(\gamma)$.
Consequently $2\nu\le h$ (for $h=0$ use integrality).
In the curved case expand $B=\sum_j B_j(T)(X-\gamma-T^e)^j$.
Each nonzero $B_j$ has degree at most $h+er$ and order at most
$(h+er)/d$. The lowest terms after substitution cannot cancel since
$1,c,\ldots,c^r$ are independent over $\Q(\gamma,a)$. Thus
$\nu\le\ell r+(h+er)/d$. If $h+er\ge d$, then $2\nu\le h$ since
$h\ge d-er$ and $d-er-2>2\ell r$. Otherwise the nonzero coefficients
have order zero, so $\nu=\ell b$ for the least index $b$ with $B_b\ne0$.
Conjugating the factor $(X-\gamma-T^e)^b$ gives $kb\le r$ and
$keb\le h$ by additivity of both degrees. In particular, in either case,
\[
 2\nu>h\ \Longrightarrow\quad
 \text{curved case},\quad \nu=\ell b,\quad b\ge1,\quad
 kb\le r,\quad keb\le h.                                           \tag{3}
\]

\lead{Polynomial exclusion.}
Apply the contact calculation to the entries of $v(Y)^{\mathsf t}V$,
and let $\nu$ be their least order. Dividing this row by $(T-a)^\nu$
gives a polynomial row nonzero at $a$. Complete by coordinate rows and
apply (2) and (1) to obtain
\[
 SG\le s-1-u+2\nu S.
\]
With $h=\min h_i$ we have $G\ge sh$, $Sh\le1$ and $s<1+u$.
Thus $S>0$ and $2\nu\ge G+(1+u-s)/S\ge(1+u)h$, with $\nu>0$.
Apply (3) to a column of least degree (its order $\nu'$ may be larger).
This forces $k\le n$, $h\ge keb>0$ and
$(1+u)h\le2\nu'=2\ell b\le(1+\rho)h$, impossible.

\lead{Simultaneous exclusion.}
Let $f$ be row zero of $V$, so $f(t)x=H$. In particular $f(a)\ne0$
since $x=O(H)$. The rows of $I_s-Wv(Y)f$ together with $f$ span at
$a$, as they recover every coordinate row. Keep $f$ and $s-1$ independent
complementary rows. Equations (1) and (2) imply
\[
                        SG\le1-(s-1)u,\qquad s\le n.               \tag{4}
\]
Any nonzero row over $\Q[T]$ annihilating $V$ defines a polynomial $B$
by using its entries as coefficients in $X$. Its value at $t$ as a row
is bounded and annihilates $z$. Since the order $\nu$ is finite,
$|B(t,Y(t))|\asymp |t-a|^\nu=H^{-2\nu S+o(1)}$. By (1),
$H|B(t,Y(t))|\ll H^{-u}$, so
\[
                  1+u\le2\nu S,\qquad SG+su\le 2\nu S.              \tag{5}
\]
Thus $S>0$ and $G<2\nu$. There is an annihilator supported on the first
$s+1$ coordinates with $h\le G$. More generally using $m'>s$ initial
coordinates, choose degree bound $h_0=\lfloor G/(m'-s)\rfloor$.
There are $m'(h_0+1)$ unknowns against at most $s(h_0+1)+G$ rational
linear equations. For $m'=s+1$, (3) forces the curved case and $k\le s$.
For $m'=n+1$ it gives $G\ge(n+1-s)keb$ and $\nu=\ell b$. Combining
(4) and (5) yields
\[
 (1+u)(n+1-s)\le(1+\rho)(1-(s-1)u).
\]
The ratio $(1-(s-1)u)/(n+1-s)$ decreases with $s$ since $nu>1$.
Replacing $s$ by $k$ therefore gives $u\le\Phi_{n,k}(\rho)$, a
contradiction. This proves the uniform assertion.
\end{proof}

\section{The search and its termination}
\lead{Schedule.}
Enumerate all admissible tests, retaining a finite increasing list $F_i$
at level $i\ge0$. Enumerate all jobs $(k,b,B)$ with $k,B$ positive
integers, $b$ rational and $0<b<W_k$. One job is executed on each edge
from level $i$ to $i+1$. For example dovetail strict comparisons, put newly
certified jobs in a first-in first-out queue, and use $(1,1/2,1)$ as
filler when necessary. Retain all tests certified by step $i$ of an
independent dovetailing, even if none have appeared. Also list all real
algebraic numbers $\eta_i$ by polynomial root isolation. Every level's
data and one further level can be computed in finite time.

For the current job choose positive integers $e,\ell$ by dovetailing until
\[
 b<\rho=2\ell/(ke)-1<W_k .
\]
The possible ratios are dense and the comparisons strict. In particular
the search works at $W_k=k$, on plateaus, and at $W_k=+\infty$. Let $N_i$ be
the largest dimension in $F_i$ or 1 if empty, and put
\[
 D_i=k(4\ell N_i+2eN_i+5).
\]
Choose $\beta_i$ by Lemma~\ref{anchor} for $F_i$ with degree $K_i>D_i$.

\lead{Invariant.}
A level $i$ node has a bounded open rational interval $J$ and an interior
center $x=\beta_i+t$, $t\in\Q$. For each test in $F_i$ the node has a
starting height $\tau\ge2$ and the center passes that test at every
$R\ge\tau$. The closure of $J$ passes it at $\tau\le R\le i+2$,
and has diameter at most $2^{-i}$. At the root take any translate inside
$I$, obtain starting heights by Lemma~\ref{anchor}, and shrink around the
center with closure inside $I$. Here and below passing a test on a closure means that every point
of the closure passes it. All finite shrinkings are effective by
continuity and strictness, for instance by rational interval evaluation
of the finitely many polynomials on a bounded neighborhood.

\lead{Search.}
At a node search for two distinct centers $z=\beta_{i+1}+t'$ with
$t'\in\Q$, each in $J$, different from $\eta_i$, and each passing all
tails of $F_i$ from their inherited starting heights. For each candidate and old
test, compute its cutoff by Lemma~\ref{anchor} and check each integer
height from the inherited start up to, but excluding, that cutoff. Require for each
center a real algebraic witness $\alpha$ of exact degree $k$ with
\[
                 \Ht(\alpha)>B,\qquad
          0<|z-\alpha|<\Ht(\alpha)^{-1-b}.                         \tag{6}
\]
Enumerate pairs $(t',\alpha)$ exhaustively, retaining successes with
distinct centers. By Lemma~\ref{anchor} for $F_{i+1}\supseteq F_i$,
each individual decision terminates. For new tests obtain starting
heights at each successful center by that lemma. Keep all old starting
heights unchanged. Choose two child intervals satisfying the invariant,
with disjoint closures inside $J$, avoiding $\eta_i$ and preserving (6)
on each closure with its own witness.

\lead{Why the search succeeds.}
First produce a temporary point of arbitrarily high degree. Choose any
real algebraic $\gamma<x$ of degree $k$ and $a=(x-\gamma)^{1/e}>0$.
Since $x\in\Q(\gamma,a)$,
\[
 [\Q(\gamma,a):\Q(\gamma)]\ge K_i/k>4\ell N_i+2eN_i+4.
\]
Choose $c$ of relative degree over $\Q(\gamma,a)$ greater than
$\max(N_i,2K_{i+1}(N_i+1),\deg\eta_i)$, possible by taking sufficiently
large absolute degree. Take convergents $t_j=p_j/q_j$ of $a$.
For $y_j=\gamma+t_j^e+c(t_j-a)^\ell$ the curved case of
Lemma~\ref{move} applies to every old test. Indeed for $n\ge k$,
$\rho<W_k\le W_n$ and $\Phi_{n,k}(\rho)\le L_n$ by monotonicity.
For $n<k$ only the baseline inequalities of the lemma are required.
Taking the maximum of the finitely many thresholds gives passage
simultaneously for every old test at every sufficiently large height
and all sufficiently large $j$. The remaining finitely many
heights from the inherited starts pass eventually since $y_j\to x$ and
$x$ passes strictly. Moreover $c$ is recovered from $y_j$ over
$\Q(\gamma,a)$, so $\deg y_j$ is at least the chosen relative degree.

Put $\alpha_j=\gamma+t_j^e$. These have degree $k$ and height
$\ll q_j^{ke}$ by clearing the translated minimal polynomial of $\gamma$.
Indeed if $f$ is that polynomial, then
$q_j^{ke} f(X-t_j^e)$ is integral and irreducible over $\Q$, and
$t_j$ is bounded. Their heights tend to infinity by bounded-degree finiteness and eventual
distinctness ($t_j$ is eventually positive). Since
\[
 0<|y_j-\alpha_j|\le |c|q_j^{-2\ell},
 \qquad 2\ell>ke(1+b),
\]
(6) holds eventually. Fix one such $y=y_j$ in $J$ passing all inherited
tails, with its witness. Its degree excludes $\eta_i$.

Now put $\gamma'=\beta_{i+1}$ and $a'=y-\gamma'$. We have
$K_{i+1}>N_i$ and
\[
 [\Q(\gamma',a'):\Q(\gamma')]\ge\deg(y)/K_{i+1}>2(N_i+1).
\]
For convergents $t'$ to $a'$, apply the plain case of Lemma~\ref{move}
to $\gamma'+t'$ for the old tests. The finitely many remaining heights
pass eventually by strictness at $y$. The open conditions in (6),
membership in $J$ and avoidance persist. Thus infinitely many distinct
translates qualify. Neither $y$ nor either qualitative threshold has to
be found by the algorithm. This proves termination at every node.

\lead{Limits and uniformity.}
Nested closures along a path determine one point, and separation gives
a computable inverse on the image by reading successive disjoint rational
intervals. The centers at level $i$ are within Hausdorff distance
$2^{-i}$ of the image since every node has extensions. This proves the
compactness assertion. The avoidance schedule ensures transcendence.
For a specified admissible test wait until it is listed, build that level
and return the maximum of its finitely many starting heights. At every
fixed height beyond this maximum the test holds on sufficiently deep
closures, so the limit satisfies the strict inequality. For each job the
witnesses on its child level similarly give a finite cover of the image
by certified lower approximations.

The jobs imply $w_k^*\ge W_k$. The mean value bound for the minimal
polynomial on a fixed bounded neighborhood gives $w_k^*\le w_k$,
also for complex witnesses by integration along a segment. The tests
give $w_k\le W_k$ and $\lambda_n\le L_n$. For example, given rational
$u>W_n$, taking a polynomial test at an intermediate rational exponent
and absorbing the derivative bound gives an effective upper cutoff
for the algebraic approximation test as well.

\section{Minimality of the simultaneous profile}
The inequality $\lambda_n(x)\ge\Phi_{n,k}(w_k(x))$ appears in
Schleischitz \cite[Theorem 3.1, (20)]{Sch}, with the roles of $n,k$
interchanged. Compare Badziahin and Bugeaud \cite[Theorem 3.1]{BB},
whose displayed bound uses a leading-coefficient condition. We include
the geometric argument of Huang \cite[Proposition 2.1]{H} to make clear
why no such restriction is needed here.

Fix $1\le k\le n$ and a transcendental
$x$. It suffices to treat $0<v<\Phi_{n,k}(w_k(x))$, as the simultaneous
exponent is nonnegative. Take finite $0<u<w_k(x)$ with
$v<\Phi_{n,k}(u)$. Put $m=n-k+1$. There exist $\sigma,\theta>0$ with
\[
 m+(k-1)\theta<\sigma,\qquad \sigma+\theta<1+u,\qquad v\sigma<\theta .
\]
Indeed at the intersection of the first two boundary lines
$\theta=(1+u-m)/k>0$ and $\theta/\sigma=\Phi_{n,k}(u)$.
Decrease $\theta$ slightly and take $\sigma$ between the boundaries.

Take integral polynomials $P$ of degree at most $k$, height $H\to\infty$
and $|P(x)|<H^{-u}$. Form the $m$ by $n+1$ matrix $A$ with rows the
coefficients of $X^jP$ for $0\le j<m$. Its least row singular value is
$\gg H$ by compactness of normalized coefficient vectors and independence
of shifts of every nonzero polynomial. In $E=\ker A$ the lattice
$E\cap\Z^{n+1}$ has rank $k$ and covolume at most
$\sqrt{\det AA^{\mathsf t}}\ll H^m$. Indeed the saturated integral row
lattice and its integral orthogonal complement have equal covolume, since
their primitive exterior products are Hodge dual up to sign. Saturation
only decreases the row covolume.

For $v_x=(1,x,\ldots,x^n)^{\mathsf t}$ the orthogonal projection $v_E$
onto $E$ satisfies $|v_E-v_x|\ll H^{-1-u}$ by the singular value estimate
and $|Av_x|\ll H^{-u}$. In $E$ take the symmetric cylinder with axial
half-length $H^\sigma$ in the direction of $v_E$ and transverse radius
$H^{-\theta}$. Its volume dominates the covolume by a factor tending to
infinity, including for $k=1$. Minkowski's theorem gives a nonzero
integral vector within $O(H^{-\theta})$ of a multiple of $v_x$ of size
$O(H^\sigma)$, since $\sigma-1-u<-\theta$. Its first coordinate cannot
vanish for large $H$, or all coordinates would tend to zero.
Changing sign gives $1\le R\ll H^\sigma$ and
$\max_i\|Rx^i\|\ll H^{-\theta}<R^{-v}$ eventually. Such $R$ are unbounded
by irrationality. This proves $\lambda_n\ge\Phi_{n,k}(w_k)$, including
infinite inputs by taking finite $u$ arbitrarily large. Maximizing proves
minimality for every prescribed prefix and finishes Theorem~\ref{main}.

\section{Computable bounds and an order-one example}
\lead{Uniform constants away from the endpoint.}
For any rational $u>W_n$ the algorithm also gives a positive rational
$c$ such that
\[
 |P(x)|\ge c\,\Ht(P)^{-u}\qquad (x\in C,\quad 0\ne P\in\Z[X],\
 \deg P\le n).
\]
After obtaining $T$, only heights below $T$ need consideration.
Each of these finitely many nonzero polynomials is nonvanishing on $C$.
Search the finite interval covers at successive levels for a positive
common rational lower bound on their absolute values. This succeeds by
compactness and decreasing mesh, and one can cap the answer at 1.
The same reasoning works for simultaneous approximation at rational
$u>L_n$. Given rational $\epsilon>0$ and the promise $W_n<\infty$,
one can find a rational $u$ strictly between $W_n$ and $W_n+\epsilon$
by refining its name. The resulting bound applies at $W_n+\epsilon$.
This method does not give a uniform positive lower bound as
$\epsilon\downarrow0$.

\lead{Effective lower witnesses.}
For a computable path and rational $v<L_n$ one may also find a
simultaneous witness beyond any requested bound by dovetailing strict
inequality checks using shrinking enclosures. For a uniform finite cover
search levels and finite ranges of denominators until each closure has
a witness throughout. This terminates by compactness, openness and the
vanishing mesh (or by a finite subcover and its Lebesgue number).

\lead{Example.}
Take $W_n=n(1+\lfloor\log_2 n\rfloor)$. The zero path in $(0,1)$,
with fixed effective enumerations and exact rational input, gives a
computable $T$-number of order one. Huang \cite[Corollary 6.2]{H}
already gives existence at every order. Here every $w_n$ is finite, $w_n/n$ is unbounded and
$\limsup_{n\to\infty}\log w_n/\log n=1$. In particular $w_1=1$.

\lead{Computing a series.}
For example, take the least eligible prime, the first
$\delta=2^{-j}$ with $j=0,1,\ldots$ meeting the strict tests,
and the least eligible $m$ for $M$. Enumerate integers by absolute
value with nonnegative first, rationals in reduced form by sum of
absolute numerator and denominator, and real algebraics by primitive
irreducible polynomial with positive leading coefficient in order of
degree plus height, then by increasing root. Use lexicographic tie
breaks and diagonal enumeration of products. For each search use the
first eligible output, testing the inequalities for $e,\ell$ likewise
by increasing finite prefixes and precision. For jobs and tests at
round $i$ try the first $i+1$ entries at precision $2^{-i}$,
retaining earlier certificates. Break ties by enumeration order.
For any finite search involving open intervals one can instead decide
the required conditions on rational closures exactly by real algebraic
root isolation. Order children from left to right. If $m_i$ is the
midpoint of the interval reached at depth $i$ along the zero path,
the real is given by the absolutely convergent rational series
\[
 m_0+\sum_{i\ge0}(m_{i+1}-m_i),\qquad |x-m_i|\le2^{-i-1}.
\]
Thus the bounds have an algorithmic interpretation even though the
size of the finite searches can be prohibitive.

\section*{Provenance}
The author posed the problem and directed the investigation. OpenAI's
ChatGPT and Codex were used to develop the proof, draft the text, search
the literature and check the arguments. Exact rational computations in
Python tested finite instances of the identities. The proof does not
depend on those computations. No formal verification of the effective
extension is claimed.

\end{document}